\documentclass[11pt,oneside,reqno]{amsart}
\usepackage[T1]{fontenc}
\usepackage{lmodern,amssymb,booktabs,microtype}
\usepackage[letterpaper,textwidth=6in,textheight=9in,centering]{geometry}
\usepackage[hidelinks,pdftitle={Six sevenths for two groups with at most thirteen distinct triples}]{hyperref}
\newtheorem{theorem}{Theorem}
\newtheorem{lemma}[theorem]{Lemma}
\newtheorem{corollary}[theorem]{Corollary}
\newcommand{\F}{\mathbb F}
\newcommand{\HH}{\mathcal H}
\newcommand{\seventh}{\tfrac17}

\title[Six sevenths for two groups]{Six sevenths for two groups\\ with at most thirteen distinct triples}
\author{Zijun Meng}
\date{27 December 2026}

\begin{document}

\begin{abstract}
Two groups divide a finite set of indivisible goods. Each agent names three
goods and is satisfied if their group receives at least one of them.
We prove that at least six sevenths of \emph{each} group can be satisfied
if at most thirteen different triples occur across the two groups.
The populations may assign different weights to the same triples.
The proof reduces the problem to eight goods and two configurations on nine
goods. For each configuration, ten explicit cuts suffice. The Fano plane
makes the fraction sharp.
\end{abstract}

\maketitle

\section{Introduction}
Segal-Halevi and Suksompong \cite{SS} introduced democratic fairness for
groups. In the case of one out of three desired goods, Ireland
\cite[Theorems 1.3 and 1.4]{Ireland} proves a general guarantee of $5/6$
and a guarantee of $6/7$ for at most eight goods. The question in
\cite[Section 7]{Ireland} is whether $6/7$ always holds. We consider the
number of distinct requests, allowing arbitrarily many agents and goods.

Let $\HH\subseteq\binom{V}{3}$ be the set of requested triples.
Write $r_T$ and $b_T$ for the fractions of the red and blue groups requesting
$T$. More generally, $r$ and $b$ can be any two probability distributions
on $\HH$. A request made by both groups counts only once toward the
limit of thirteen. For either distribution $w$, set
\[
 w(S)=\sum_{T\in\HH,\ T\subseteq S} w_T .
\]
If red receives $P$ and blue receives $Q=V\setminus P$, their respective
losses (fractions unsatisfied) are $r(Q)$ and $b(P)$.

\begin{theorem}\label{main}
If $|\HH|\le13$, there is a partition $V=P\sqcup Q$ such that
\[
                  r(Q)\le \seventh \qquad\text{and}\qquad b(P)\le \seventh .
\]
The constant $1/7$ cannot be decreased.
\end{theorem}

\begin{proof}[Sharpness of Theorem~\ref{main}]
Use the seven lines of the Fano plane, with one agent per line in each
group, as in \cite[Section 1.1]{Ireland}. On points $0$ through $6$ the
lines can be written
\[
   012,\quad034,\quad056,\quad135,\quad146,\quad236,\quad245.
\]
One group receives at most three
points. If these form a line, the agent requesting that line in the other
group loses. Otherwise the smaller side meets at most six lines.
Indeed, three noncollinear points meet $3\cdot3-3=6$ lines, and two points
meet just five. Thus some group loses at least one of its seven agents.
\end{proof}

\pagebreak[3]
\section{Reduction to two configurations}\label{sec:reduction}

\subsection{Merging goods}
Delete unrequested goods. Whenever two goods occur together in no triple,
identify them, adding the weights of requests that become identical in
each group separately. All requests still have three distinct goods.
Giving the two original goods to the owner of the merged good preserves
each agent's outcome. Repeat until every pair occurs. If $v$ goods remain,
then $\binom v2\le 3|\HH|\le39$, so $v\le9$. We reuse $\HH$ for this reduced
family.

\subsection{At most eight goods}
We recall Ireland's argument \cite[Theorem 1.4]{Ireland}. Embed the goods
in $\F_2^3$. Each of the fourteen affine planes gives a choice of $P$ by
intersection with the goods. Every triple belongs to exactly one plane,
and the complement of a plane is another plane. Thus the sum of
$r(Q)+b(P)$ over the fourteen choices is $2$. Some choice has combined
loss at most $1/7$, as required.

\subsection{Nine goods}
Use the digits $0,\ldots,8$ for goods and write $ijk$ for a triple.
The column indices in Table~\ref{templates} name request types, not goods.
For instance, type $0$ of $Y$ requests goods $1,2,3$.

\begin{table}[htbp]
\centering\small
\caption{The two templates. A type may have zero weight in either group.}
\label{templates}
\setlength{\tabcolsep}{4.2pt}
\renewcommand{\arraystretch}{1.14}
\begin{tabular}{@{}c*{13}{c}@{}}
\toprule
$i$&0&1&2&3&4&5&6&7&8&9&10&11&12\\
\midrule
$X$&012&345&678&036&147&258&048&156&237&057&138&246&013\\
$Y$&123&124&025&026&017&018&034&156&278&357&368&458&467\\
\bottomrule
\end{tabular}
\end{table}

\begin{lemma}\label{classification}
Every pair-covering family of at most thirteen distinct triples on nine
goods is, up to relabeling, $X$, $X$ without its last triple, or $Y$.
\end{lemma}
\begin{proof}
Covering $36$ pairs requires at least twelve triples. With twelve, every
pair occurs once, and each point lies in four triples. We show that the
family is the affine plane of order three. Fix a triple $L$. Exactly nine
other triples meet $L$. Each point outside $L$ lies in three triples
meeting $L$ and one disjoint from it. The two disjoint from $L$ therefore
partition its complement. Regard the resulting three disjoint triples
as rows. Each of the nine remaining triples meets every row once.
The third-row point is a Latin square function of the first two points.
Permuting labels within rows makes its first row and first column
$0,1,2$. The remaining entries are forced, giving addition modulo three.
This gives the unique system, realized by columns $0$ to $11$ of $X$.

For thirteen triples, form a multigraph with one edge for each occurrence
of a pair beyond its first. The graph has three edges and every degree
is even, since a point in $d$ triples has excess degree $2d-8$.
The graph is loopless, so its edges form a triangle $S$.
If $S$ itself is a request, deleting it leaves the affine plane above.
The deleted triple is noncollinear in that plane, since requests are
distinct. An affine change of coordinates takes any ordered noncollinear
triple to $0,1,3$ in the row-major labeling of $\F_3^2$, giving $X$.

Otherwise label $S=\{0,1,2\}$. Each pair in $S$ occurs twice, giving six
triples with two points in $S$. Their outside points are distinct, since
two pairs in $S$ intersect and no pair joining $S$ to its complement repeats.
Group these outside points into pairs $34,56,78$ according to the omitted
point $0,1,2$, respectively. Now $0$ still needs to be paired with $3$
and $4$, but cannot meet any other point again. This forces $034$.
Similarly $156$ and $278$ are forced. The last four triples each take one point from each outside
pair and cover every cross-pair once. Their third choices form a Latin
square of order two, unique up to swapping labels. These are precisely
the last four columns of $Y$.
\end{proof}

\pagebreak[3]
\section{Ten cuts for each configuration}
For a four-element set $A$ let $I(A)$ be the indices of the triples
contained in $A$, and write $\bar A=V\setminus A$. The order of the
two sides can be chosen separately for each cut. For a fixed group
with weights $w_i$, call a set of indices \emph{heavy} if its total
weight exceeds $1/7$. In particular, a heavy index has $w_i>1/7$.

\begin{table}[htbp]
\centering
\caption{Cuts on nine goods. Only the $A$ columns list goods. All entries in
the $I$ columns are sets of type indices from Table~\ref{templates}.}
\label{cuts}
\renewcommand{\arraystretch}{1.19}
\setlength{\tabcolsep}{8pt}
\begin{tabular}{@{}rccc@{\hspace{22pt}}ccc@{}}
\toprule
&\multicolumn{3}{c}{Template $X$}&\multicolumn{3}{c}{Template $Y$}\\
\cmidrule(lr){2-4}\cmidrule(lr){5-7}
Cut & $A$ & $I(A)$ & $I(\bar A)$ & $A$ & $I(A)$ & $I(\bar A)$\\
\midrule
1&1257&$\varnothing$&$\{3,6\}$&0678&$\varnothing$&$\{0,1\}$\\
2&1346&$\varnothing$&$\{5,9\}$&1478&$\varnothing$&$\{2,3\}$\\
3&0247&$\varnothing$&$\{7,10\}$&2358&$\varnothing$&$\{4,12\}$\\
4&0158&$\varnothing$&$\{8,11\}$&2457&$\varnothing$&$\{5,10\}$\\
\midrule
5&3568&$\varnothing$&$\{0,4\}$&1268&$\varnothing$&$\{6,9\}$\\
6&0268&$\varnothing$&$\{1,4\}$&0248&$\varnothing$&$\{7,9\}$\\
7&0235&$\varnothing$&$\{2,4\}$&0146&$\varnothing$&$\{8,9\}$\\
\midrule
8&0128&$\{0\}$&$\{1\}$&0348&$\{6\}$&$\{7\}$\\
9&2345&$\{1\}$&$\{2\}$&1456&$\{7\}$&$\{8\}$\\
10&3678&$\{2\}$&$\{0\}$&2678&$\{8\}$&$\{6\}$\\
\bottomrule
\end{tabular}
\end{table}

\begin{proof}[Proof of Theorem~\ref{main}]
It remains to treat the two templates in Lemma~\ref{classification}.
Assign weight zero to the last type of $X$ if it is absent. Table~\ref{cuts}
can be checked by containment. For example, in cut 1 for $X$, the set
$1257$ contains no triple, and its complement $03468$ contains exactly
$036$ and $048$, of types $3$ and $6$.

Suppose no allocation works. In each of cuts 1 to 7, the group receiving
$\bar A$ has zero loss. Giving $A$ to either group must then make that
group lose more than $1/7$. Thus \emph{each} of the seven pairs in the
$I(\bar A)$ column is heavy for \emph{both} groups.

Set $(i,j,k,\ell)=(0,1,2,4)$ for $X$ and $(6,7,8,9)$ for $Y$. Fix either
group. The first four pairs are disjoint and avoid $i,j,k,\ell$. They use
more than $4/7$ of its mass. Consequently
\[
 w_i+w_j+w_k+w_\ell<3/7,\qquad
 \min\{w_i,w_j,w_k\}+w_\ell>1/7 ,
\]
where the second inequality follows from cuts 5 to 7. At most one of
$i,j,k$ is heavy. Indeed, if two were heavy, adding the weight of the
remaining index together with $\ell$ would give a sum greater than $3/7$.

In cuts 8 to 10, give $A$ to blue. The lost types, red first, are
\[
 (i,j),\qquad (j,k),\qquad (k,i).
\]
Each index occurs once in each position. At most one cut fails for red
and at most one fails for blue. At least one cut works for both groups,
a contradiction.
\end{proof}

\pagebreak[3]
\section{Consequences}

\subsection{An obstruction to a combined loss bound}
The proof for eight goods controls the sum of the two losses. Already
on nine goods this stronger conclusion can fail. Give each group the
uniform distribution on the twelve affine lines of $X$. If one side has
size $s$ and $M$ lines are monochromatic, counting pairs on the same
side gives
\[
 \binom{s}{2}+\binom{9-s}{2}=3M+(12-M)=12+2M.
\]
The left side is at least $16$, so the combined loss is at least
$2/12=1/6$. Cut 8 for $X$ gives each group loss $1/12$, which is optimal
for the larger loss. Thus the two separate bounds in Theorem~\ref{main}
reach instances for which a combined loss of $1/7$ is impossible.

\begin{corollary}
In a nonempty finite $3$-uniform multihypergraph with $m$ edges and
at most thirteen distinct edges, the vertices can be partitioned so that
each part contains at most $\lfloor m/7\rfloor$ edges, counting multiplicity.
\end{corollary}
\begin{proof}
Use the same distribution in both groups, giving each triple its
multiplicity divided by $m$. Apply Theorem~\ref{main} and use integrality.
\end{proof}

\subsection{Finding an allocation}
The reduction in Section~\ref{sec:reduction} is constructive. Keep the original goods
in each merged block. Once at most nine blocks remain, test the at most
$2^9=512$ assignments and return the first one satisfying both inequalities.
This avoids identifying the template. The theorem leaves open the
unrestricted question of Ireland \cite{Ireland}, even for nine goods
with more than thirteen request types.

\section*{Verification}
The accompanying \texttt{FairTriples.lean} uses Lean 4.34.1 and its
standard library. Theorems \texttt{fair\_X} and \texttt{fair\_Y} prove
existence of an allocation for arbitrary natural-number counts for both
groups, with the cuts checked by reduction. Their only reported axioms
are \texttt{propext}, \texttt{Classical.choice} and \texttt{Quot.sound}.
The reduction, classification, eight-good argument and extension to real
weights are proved on paper. The separate Python script
\texttt{check\_triples.py} enumerates all 840 labeled twelve-triple systems
and, for a fixed excess triangle, 720 systems of type $X$ and 180 of type
$Y$. It also checks the cuts, the sharp example and the eight-good counts.

\section*{Use of artificial intelligence}
GPT-6.3 Astra is used to assist in this project, including selecting this question, developing the argument,
searching for the cuts, writing the verification code and drafting the text.


\begin{thebibliography}{2}
\bibitem{Ireland} D. Ireland.
\emph{Two groups, three wanted goods: five sixths can always be satisfied},
preprint, 2026. \href{https://hexagonmath.org/pdf/2612.07605v1}{Hexagon 2612.07605v1}.
\bibitem{SS} E. Segal-Halevi and W. Suksompong.
\emph{Democratic fair allocation of indivisible goods},
Artificial Intelligence \textbf{277} (2019), 103167.
\href{https://doi.org/10.1016/j.artint.2019.103167}{doi:10.1016/j.artint.2019.103167}.
\end{thebibliography}
\end{document}